\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs}
\usepackage[left=25mm,right=25mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{16,66,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Units in maximum zero-sum free sets in cyclic groups},pdfauthor={Guoqing Wang and Xiangneng Zeng}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\file}[1]{{\small\ttfamily\color{ink}#1}}
\newcommand{\revision}[1]{\begingroup\ifdefined\ShowEarlierChanges\color{blue}\fi#1\endgroup}
\newcommand{\currentedit}[1]{\revision{#1}}
\newcommand{\guyedit}[1]{\revision{#1}}
\newcommand{\edit}[1]{\begingroup\ifdefined\ShowEarlierChanges\color{blue}\fi#1\endgroup}
\newcommand{\checked}[1]{\begingroup\ifdefined\ShowChanges\color{blue}\fi#1\endgroup}
\newcommand{\Ol}{\mathsf{Ol}}
\newenvironment{updated}{\begingroup\ifdefined\ShowEarlierChanges\color{blue}\fi}{\par\endgroup}
\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}}
\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\thispagestyle{plain}
\begin{center}
\edit{\LARGE\bfseries Units in maximum zero-sum free sets\\[3pt]
in cyclic groups\par}
\medskip
\revision{\large Guoqing Wang \quad and \quad Xiangneng Zeng\par}
\end{center}

\begin{abstract}
Let $\mathbb Z/m\mathbb Z$ be the cyclic group of order $m\ge2$.
A subset $A$ is \emph{zero-sum free} if no nonempty subset of $A$
has sum zero. In 1974, J.~S. Devitt and C.~Lam asked for which $m$
a zero-sum free set of maximum cardinality can consist entirely
of nonunits. 
Erd\H os and Graham restated this problem in 1980. In this paper, we answer this question completely by showing that such a set
exists if and only if \mbox{$m\in\{12,18,24,30\}$}.
We also prove that every modulus admits a maximum set containing
$1$ and derive density estimates that answer two further questions
of Devitt and Lam.
\end{abstract}

\section{Introduction}
\currentedit{Let $m\ge2$. A subset of $C_m=\mathbb Z/m\mathbb Z$ is
\emph{zero-sum free} if no nonempty subset has sum zero.
Let $a(m)$ be the maximum size of a zero-sum free subset of $C_m$
and $b(m)$ the corresponding maximum for sets consisting entirely
of nonunits.

\edit{In 1974, J.~S. Devitt and C. Lam posed the following question.}
\begin{quote}\itshape
For which integers $m$ does $a(m)=b(m)$ hold?
\end{quote}
Erd\H os and Graham \checked{\cite[pp.~95, 110]{EG}} restated this question in 1980. In this paper we answer this question
completely in the following theorem.\par}
\begin{theorem}\label{thm:classification}
For every integer $m\ge2$,
\[
 b(m)=a(m)\quad\Longleftrightarrow\quad m\in\{12,18,24,30\}.
\]
At these four orders the common values are respectively $4,5,6,7$.
\end{theorem}

\guyedit{R.K. Guy \cite[C15, p.~130]{Guy} further asked whether there
exists an integer $m$ for which \emph{every} maximum zero-sum free
subset of $C_m$ consists entirely of nonunits. The following
consequence of Theorem~\ref{thm:classification} answers his question
negatively.}
\begin{corollary}\label{cor:guy}
For every $m\ge2$ there is a maximum zero-sum free subset of $C_m$
containing $1$. Thus no modulus has the property asked for by Guy.
\end{corollary}
\begin{proof}
Outside the four exceptional orders, Theorem~\ref{thm:classification}
ensures that a maximum set contains a unit. Multiply by its inverse.
\edit{For the four exceptions, the last column of Table~\ref{tab:witness}
in Section~\ref{sec:basic} gives the required sets.}
\end{proof}

\checked{Xue \cite[\S2.1]{Xue} reports a formula for $a(m)$ at every order.
His constructions contain $1$ for $m\ge6$, so the formula would also
give Corollary~\ref{cor:guy}, the smaller cases being immediate.
The formula alone cannot exclude a second maximum set consisting
entirely of nonunits. Our proof is independent of it.}

\checked{For all sufficiently large $m=25s(s+1)/2$ with
$s\equiv1,2\pmod4$, the normal form of Han, Liu and Zhong
\cite[Theorem~1.2(2)]{HLZ} already gives $b(m)<a(m)$, since
it contains $1$ after an automorphism of $C_m$.}

\edit{Section~\ref{sec:frequencies}} answers two further questions
of Devitt and Lam about $a(m)$.

\clearpage
\section[Proof of Theorem 1]{\edit{Proof of Theorem~\ref{thm:classification}}}\label{sec:basic}
\edit{Outside the four exceptional orders, it suffices to find an integer
$k=k(m)$ such that $b(m)<k\le a(m)$. We construct a zero-sum free
set of size $k$ containing $1$ and show that no zero-sum free set
of $k$ nonunits exists. Since zero-sum freeness passes to subsets,
this also excludes larger sets of nonunits.}

Put $T_j=j(j+1)/2$, $M_0=T_{450}+1=101\,476$ and
\[
 j(m)=\left\lfloor\frac{\sqrt{8m+9}-1}{2}\right\rfloor .
\]
\edit{We take}
\[
 k(m)=\begin{cases}
 1 & m=2,3,\\
 2 & m=4,5,\\
 \max\{j(m),\,{\bf1}_{2\mid m}\lfloor\sqrt{2m-1}\rfloor\}
       &6\le m<M_0,\\
 \max\{j:T_j<m\}&m\ge M_0 .
 \end{cases}
\]
For $m\le5$ or $m\ge M_0$ take the first $k(m)$ positive integers.
For the middle range we use the two constructions in the
proof of \cite[Proposition~6.1(2)]{HLZ}. We verify them directly
for every $m\ge6$. At size $j=j(m)$ take
$\{-2,1,3,\ldots,j\}$. Since $T_{m-2}>m+1$, we have
$j\le m-3$, so these residues are distinct.
The positive terms sum to $T_j-2<m$
and no selection sums to $2$. If $m=2n$ and $l=\lfloor\sqrt{2m-1}\rfloor>j$,
use $n$ and the first $l-1$ terms of
\[
                     1,n+1,2,n+2,3,n+3,\ldots .
\]
These terms are distinct. Apart from $n$ their positive reductions
modulo $n$ sum to $\lfloor l^2/4\rfloor<n$, proving the assertion.

\begin{updated}
For $m\ge M_0$ we use the extension argument of Han, Liu and Zhong
and the Chinese remainder theorem. For $m<M_0$ we use subgroup
bounds, projections and exact subset-sum searches. The quantitative
estimates, the proofs of the finite tests and the computational
certificates are supplied in the accompanying supplements and form
part of the proof. \checked{For related searches and projections
in the study of $a(m)$, see Xue \cite[\S3 and Appendix~B]{Xue}.}
\end{updated}

\begin{updated}
\currentedit{For $A\subseteq C_m$ write
\[
 \sigma(A)=\sum_{a\in A}a,\qquad
 \Sigma(A)=\{\sigma(B):\varnothing\ne B\subseteq A\},\qquad
 \Sigma^{*}(A)=\Sigma(A)\cup\{0\}.
\]
Thus $A$ is zero-sum free if and only if $0\notin\Sigma(A)$.}
The support of $U$ is $\Sigma^{*}(U)$. Write
$\mathsf{r}_U(x)=|\{V\subseteq U:\sigma(V)=x\}|$.
For disjoint parts $U,V$ of a zero-sum free set in $C_m$ we have
\begin{equation}\label{eq:basic}
 |\Sigma^{*}(U)|+|\Sigma^{*}(V)|\le |\Sigma^{*}(U\cup V)|+1\le m+1,\qquad
 \Sigma^{*}(U)\cap(-\Sigma^{*}(V))=\{0\}.
\end{equation}
Indeed $\Sigma^{*}(U)$ and $\sigma(U)+\Sigma^{*}(V)$ meet only at the
full sum of $U$, by taking complements in $U$.

If $U$ has no distinct opposite terms, changing the signs on
$R\subseteq U$ gives $U'=(U\setminus R)\cup(-R)$ and
\[
 \mathsf{r}_{U'}(x)=\mathsf{r}_U(x+\sigma(R)).
\]
Indeed, toggle membership of $R$. Thus $U$ admits a zero-sum free
signing precisely when some sum is uniquely represented.
In particular, every signing of a zero-sum free set retains a
uniquely represented sum. A change of sign preserves nonunits.
\end{updated}

For $0\in D$ let $jD$ be its $j$-fold sumset, allowing repetitions,
with $0D=\{0\}$. The length of $x$ in $D$ is the least $j$ with
$x\in jD$. Write $z_+=\max(z,0)$.
\checked{The next lemma adapts the word-length argument of
Liu \cite[Appendix~A]{Liu}.}

\begin{lemma}\label{lem:boundary}
Let $X\subset C_N$, $w=\min(|X|,N-|X|)$, and let $D$ be symmetric,
contain zero and generate $C_N$. Put
$d=\max_{u\in D}|(X+u)\setminus X|$.
If $w>0$, then
\[
 d\sum_{j\ge0}(2w-|jD|)_+\ \ge\ w^2 .
\]
If $D=\{0\}\cup U\cup(-U)$ and $X=\revision{\Sigma^{*}}(U)$, then $d$
is at most the largest decrease of $|X|$ on deleting one term.
\end{lemma}
\begin{proof}
The boundary is unchanged by passing to the complement, so use the
smaller side. The sum of the intersection sizes with all its translates
is $w^2$. On the $2w$ shortest displacements the boundaries
therefore sum to at least $w^2$. A displacement of length $l$ costs
at most $ld$, by subadditivity. The sum of these lengths is the
displayed sum, by counting lengths greater than $j$.
\checked{The boundary is the same for $u$ and $-u$, so it suffices to take
$u\in U$ for the last assertion.} Write $X=Z\cup(Z+u)$ with
$Z=\revision{\Sigma^{*}}(U\setminus\{u\})$. Then
$(X+u)\setminus X\subseteq(Z+2u)\setminus(Z+u)$, proving the claim.
\end{proof}

\edit{We first prove the required upper bound for $m\ge M_0$.}

\begin{theorem}\label{thm:effective}
Let $T_k<m\le T_{k+1}$. If $m\ge101\,476$, then $b(m)<k$.
\end{theorem}

\edit{For the proof of Theorem~\ref{thm:effective}, assume
$m\ge M_0$ and $T_k<m\le T_{k+1}$, so $k\ge450$.}
Suppose to the contrary that $S$ is a
zero-sum free set of $k$ nonunits in $G=C_m$. Our argument combines
the growth method of Liu \cite{Liu} with the extension of an interval
of cosets in Han, Liu and Zhong \cite[Lemma~3.2(2a)]{HLZ}.
\revision{The extension lemma has no large-size hypothesis. We construct
the required interval of doubly represented sums. This step is needed
because a set of maximum size need not minimize the number of subset
sums. In particular, $\lvert\Sigma^{*}(S)\rvert\le m$ does not give
the bound $\lvert\Sigma^{*}(S)\rvert\le T_k$ in
\cite[Proposition~4.2]{HLZ}.}

Write
\[
 \rho=\begin{cases}.775&450\le k<1600,\\ .82&k\ge1600,\end{cases}
 \qquad
 \theta=\begin{cases}.925&450\le k<1600,\\ .94&k\ge1600.\end{cases}
\]
\revision{Parts A--F of Supplement~I give the numerical estimates.
For $450\le k<1600$ the programs \file{verify\_large.py} and
\file{price\_check.py} provide integer and rational checks.
For $k\ge1600$ the estimates are analytical.}

For $U\subseteq S$ of size $i\ge\rho k$, put $D=\{0\}\cup U\cup(-U)$.
We use the following estimates proved in Part~A of the supplement.
Every such $U$ satisfies
\begin{equation}\label{eq:eff-basic}
 |\revision{\Sigma^{*}}(U)|>\lceil m/2\rceil,\qquad \langle U\rangle=G,\qquad
 |jD|\ge\min(m,2ij)\quad(j\ge1).
\end{equation}
Here the last assertion uses the nonunit assumption. In the
Hamidoune--Plagne alternative \cite[Theorem~3.1]{BGGH}, a progression
with insufficient growth would leave too few places vacant even
in its first two positive cosets.

\begin{lemma}\label{lem:eff-slow}
For some such $U$ and some integer $21\le r\le41$,
\[
                         |rD|<2.92ri.
\]
\end{lemma}
\begin{proof}
Otherwise, for every such $U$ and $j\ge21$, write $j$ as a sum of
$a=\lfloor j/21\rfloor$ integers from $21$ to $41$.
If $jD$ is proper with stabilizer of order $b$, the image of $D$
modulo the stabilizer occupies at least three classes by symmetry
and generation. Kneser's theorem gives
\[
 |jD|\ge(2j+1)b,\qquad |jD|\ge2.92ji-(a-1)b.
\]
Thus $|jD|\ge\min(m,2.85ji)$, since $2.92/(1+1/42)>2.85$.

Start with $X=\{0\}$ and $U=S$. Repeatedly transfer to the chosen
part a term $u\in U$ maximizing $d=|(X+u)\setminus X|$, replacing
$X$ by $X\cup(X+u)$ and deleting $u$ from $U$. While $i\ge\rho k$
we have $X\cap(-\revision{\Sigma^{*}}(U))=\{0\}$, so $x=|X|$ satisfies
\begin{equation}\label{eq:eff-budget}
                   x+|\revision{\Sigma^{*}}(U)|\le T_{k+1}+1,\qquad 2x\le m .
\end{equation}
Indeed $|\revision{\Sigma^{*}}(U)|>\lceil m/2\rceil$ by the bounds in Part~A.
Apply Lemma~\ref{lem:boundary} with the two growth bounds on $jD$ to obtain
\[
 d\ge \frac{x^2}{\displaystyle\sum_{0\le j<21}(2x-2ij)_+
                  +\sum_{j\ge21}(2x-j\lfloor2.85i\rfloor)_+}.
\]
Averaging over $2i-1$ nonzero shifts
also gives $d\ge x(2i-x)/(2i-1)$. Part~B of the supplement proves
that these gains and the support bounds of Part~A violate
\eqref{eq:eff-budget} before the unused size falls below $\rho k$.
\end{proof}

\edit{The bound on $|rD|$ places most of $U$ in a short interval
of cosets in a cyclic quotient.}

\begin{lemma}\label{lem:eff-lift}
For the $U$ of Lemma~\ref{lem:eff-slow} there are a set
$U'\subseteq U$, a subgroup $H<G$ of order $h$, a generator
$g+H$ of $G/H$ and a positive integer $v$ such that
\[
 |U'|>\theta i,\qquad U'\subseteq\bigcup_{j=-v}^v(jg+H),
 \qquad vh<1.506i.
\]
\end{lemma}
\begin{proof}
Let $\ell(x)$ be word length in $D$ and $f(x)=(r-\ell(x))_+$.
For $c\in U$, $|f(x+c)-f(x)|\le1$, with equality possible only
in $rD$. Since $2.92ri<m$, \eqref{eq:eff-basic} gives
\[
 V=\sum_x f(x)^2
   =\sum_{j=0}^{r-1}(2r-2j-1)|jD|
   \ge 2i\sum_{j=1}^{r-1}j^2 .
\]
Give a character $\chi$ probability $|\sum_x f(x)\chi(x)|^2/(mV)$.
Parseval gives total probability one and
$\mathbb E(1-\Re\chi(c))\le |rD|/(2V)$.
The trivial character has probability at most $|rD|/m<5.84r/k$.
Average over $U$ and condition on nontrivial characters.
\checked{For each $c\in U$ write $\chi(c)=\exp(2\pi\mathrm i t_c)$
with $-1/2\le t_c<1/2$. Since $1-\cos(\pi/7)>.099$, for some
such $\chi$ the fraction of terms with $|t_c|\ge1/14$ is at most}
\[
 E=\frac{1.46r}{.198(1-5.84r/k)\sum_{j=1}^{r-1}j^2}<1-\theta .
\]
Keep the other terms as $U'$. Part~C verifies this comparison and
that $U'$ still generates $G$. For the latter, a proper subgroup
would give two disjoint translates of a smaller ball inside $rD$.

\checked{Put $d=\operatorname{ord}(\chi)$ and $\delta=\gcd\{dt_c:c\in U'\}$.
These integers are not all zero since $U'$ generates $G$ and $\chi$
is nontrivial. Set $z_c=dt_c/\delta$ for $c\in U'$.} Put
\[
 Y=\{(0,0)\}\cup\{\pm(z_c,c):c\in U'\},\quad
 \Lambda=\langle Y\rangle\le\mathbb Z\times G,\quad
 H=\{b:(0,b)\in\Lambda\}.
\]
Choose $(1,g)\in\Lambda$. Each level $j$ has group coordinates
$jg+H$, and $g+H$ generates $G/H$. Write $v=\max|z_c|$,
$h=|H|$, $M=vh$. \checked{For $(j,b)\in\Lambda$ we have
$\chi(b)=\exp(2\pi\mathrm i\delta j/d)$, as this holds on $Y$.
Thus $H\subseteq\ker\chi$, $h\le m/d$ and $v<d/(14\delta)$,
so $M<m/14$.}
Projection to $G$ is injective on $sY$ whenever $2sM<m$,
since equal group coordinates force equal heights modulo $m/h$.

Choose $y\in Y$ of height $v$ and let $J$ be the image of $Y$ in
$\Lambda/\langle y\rangle$. This quotient has order $M$.
Each class has exactly one representative of height between $1$
and $v$, and there are $h$ choices at each height.
For $a_0=|U'\cap H|$,
\[
 |J|\ge\max(|U'|-a_0,2a_0)\ge2|U'|/3,\qquad |Y|\ge 2|U'|.
\]
Indeed the nonzero heights can be oriented positively without
collisions. \checked{If $jJ$ is proper with period $K$ and $j\ge1$,
then $J$ meets at least three $K$-cosets, by symmetry and generation.
Kneser's theorem gives $|jJ|\ge j|J+K|-(j-1)|K|
\ge(2j+1)|J|/3$. Thus $|jJ|\ge\min(M,(2j+1)|J|/3)$.} Each occupied fibre over $jJ$
gains two points on adding $\pm y$ to its extremes. Each new fibre
has at least one point. Hence
\begin{equation}\label{eq:eff-lattice}
 |sY|\ge |Y|+|J|+2\sum_{j=2}^{s-1}|jJ|+|sJ|\qquad(s\ge2).
\end{equation}

Write $r=7a+e$ with $0\le e<7$. The period of $rD$ has order at most
$|rD|/(2r+1)<1.46i$. Applying Kneser's theorem to $a$ copies of $7D$
and, if $e>0$, one copy of $eD$, gives
\[
 |7Y|\le |7D|<(7\cdot2.92+1.46+.92e/a)i .
\]
Comparison with \eqref{eq:eff-lattice} at $s=7$ gives $M<2.70i$.
Now $2rM<221.4k<m$, so $|rY|<2.92ri$.
Using the bounds on $a_0$ in Part~C gives successively
$|J|>.75i$, $M<1.66i$, $|J|>.78i$, $M<1.53i$, by
\eqref{eq:eff-lattice} at $s=r$. The comparisons are detailed there.
Thus $2J$ is full. A final substitution gives
$2.92ri>2.63i+(2r-3)M$, proving the lemma.
\end{proof}

\edit{Fix $U',H,g,v$ as in Lemma~\ref{lem:eff-lift}.
We count the nonunits in each coset of $H$.}
Write $q=m/h$. Call $j$ the height of a point in $jg+H$, using
$0\le j<q$. Let $P(n)$ be $h$ times the least total height of $n$
distinct nonunits of positive height, allowing rows to repeat with
period $q$ at successive positive integers as a relaxation. To make
this precise, the capacity at each $j\ge1$ is
\[
 c_j=h-h\beta\,{\bf1}_{(j,q)=1},\qquad
 \beta=\prod_{\substack{p\mid m\\p\nmid q}}(1-1/p),
\]
and one fills these capacities in increasing order. If no places
are available set $P(n)=+\infty$ for $n>0$. Indeed in $jg+tq$
with $0\le t<h$, primes dividing $q$ exclude the entire row from
the units exactly when $(j,q)>1$. Each other prime divisor of $m$
excludes one residue of $t$ modulo that prime. Their product
divides $h$, so the Chinese remainder theorem gives $c_j$.
In particular the number of vacancies among the first $v$ rows is
at least $h\beta\#\{1\le j\le v:(j,q)=1\}$. Weighting these vacancies
gives, for every positive integer $t$,
\begin{equation}\label{eq:eff-crt}
 P(n)\ge htn-h^2T_{t-1}
       +h^2\beta\sum_{\substack{1\le j<t\\(j,q)=1}}(t-j).
\end{equation}
This amounts to charging height $t$ to each term and then allowing
every possible saving below $t$.

\edit{To see why the weights in \eqref{eq:eff-crt} matter,
consider first the unweighted count.}
\checked{In this comparison $H,g,v$ are chosen afresh, with
$q=m/h$ and $\beta$ defined as above for this choice.}
Suppose $S$ generates $C_m$ and $k$ is sufficiently large for
\cite[Propositions~3.3(2) and 4.2]{HLZ}. Under the additional
hypothesis $|\revision{\Sigma^{*}}(S)|\le T_k$, Proposition~4.2 gives a subgroup
$H<C_m$ of order $h$ and an element $g$ such that a signing of
some $C\subseteq S$, $|C|\ge4k/5$, lies in the cosets
$H,g+H,\ldots,vg+H$ with $1\le v<|\langle H,g\rangle/H|$ and
\[
 u=vh-|C\setminus H|,\qquad (u+1)^4\le k/2^{40}.
\]
Proposition~3.3(2) then gives $S\subseteq\langle H,g\rangle$.
Since $S$ generates $C_m$, we have $\langle H,g\rangle=C_m$.
Thus $g+H$ generates $C_m/H$ and $|\langle H,g\rangle/H|=m/h=q$.

Write $r=\omega(q)$ for the number of distinct prime divisors
of $q$, $D=2^{r-1}$ and $N_v=\#\{1\le j\le v:(j,q)=1\}$.
Inclusion--exclusion gives $N_v\ge v\varphi(q)/q-(D-1)$,
since only the $D-1$ nontrivial positive terms can lose by
rounding down. As $N_v\ge1$, it follows that
$DN_v\ge v\varphi(q)/q$. The CRT now gives
\[
 u\ge h\beta N_v\ge \frac{vh\,\varphi(m)}{Dm},
 \qquad
 \frac{Dm}{\varphi(m)}
 \le\frac12\prod_{p\mid m}\frac{2p}{p-1}<6m^{1/3}.
\]
For the last bound, $2p/(p-1)\le p^{1/3}$ from $p=11$ on,
and the first four primes contribute a factor at most
$35/210^{1/3}<6$ after division by $2m^{1/3}$.
There are at most $h/2$ terms in $H$ since distinct opposites
are excluded. Thus $4k/5\le vh+h/2\le3vh/2$, and $m\le T_{k+1}<k^2$
gives $u>(4/45)k^{1/3}$. This contradicts $u+1\le k^{1/4}/1024$.

\edit{The preceding argument requires $|\Sigma^{*}(S)|\le T_k$.
We now return to $U',H,g,v$ from Lemma~\ref{lem:eff-lift}.
The weighted bound \eqref{eq:eff-crt} allows us to use only
$|\Sigma^{*}(S)|\le m$ and gives an explicit threshold.}

\begin{lemma}\label{lem:eff-run}
Reserve one term $y$ of $U'$ of nonzero height. Orient the other
nonzero-height terms of $U'$ into levels $1,\ldots,v$ and call the
resulting set $B$. Put $a=|S\cap H|$, $M=vh$. For some integer
$z\ge0$ and some $B_0\subseteq B$ with $|B_0|\ge|B|-z$,
$\revision{\Sigma^{*}}(B)$ contains a run of $L$ consecutive full cosets, where
\[
 L\ge\sum_{b\in B_0}j_b,\qquad
 P(|B|-z)>m/2+M,\qquad P(k-1-z-a)\ge m+M .
\]
Here $j_b$ denotes the height of $b$.
\end{lemma}
\begin{proof}
\checked{The reserve exists since $|U'\cap H|\le h/2\le vh/2<.753i<|U'|$.}
Parts~D and E of the supplement verify
the cost and the two inequalities, using \eqref{eq:eff-crt}.
Before adjoining the reserved term $y$, no run can
fill the quotient. Otherwise the signed terms used so far would
have full support in $G$. Reversing the sign changes translates
this support, so some subset of the original terms would sum
to $-y$, giving a nonempty zero sum with $y$. A pair
of terms with difference $d$ gives a translate of $\{0,d\}$.
For $d\ne0$ of height $j\le v$ there are at least $2|B|-M-jh$
ordered pairs, by intersecting $B$ with $B+d$. Each used term rules
out at most two pairs. First use $\lceil\log_2 h\rceil$ disjoint
pairs with differences successive powers of two times a generator
of $H$, starting with the generator. This gives a full coset.
From a run of length $l$ a further pair with difference $jg$,
$1\le j\le l$, gives length $l+j$.

Once we reach length $v$, each unused term extends the run by its
height. We may start this last step earlier if more than $(v-l)h$
terms remain, for then some remaining height is at most $l$ and
the same test persists on adjoining it. The cost $z$ counts terms
spent before this extension. When $v$ is small we also use direct
constructions from a frequent height or from restricted sums in
one or two rows. We adapt the proof of
\cite[Lemma~3.1]{HLZ}. Part~D proves the two-row estimate using
a bound on the sum of the two occupancies, and verifies that the
tests cover every case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:effective}]
Apply the preceding lemmas. We have $hL\ge P(|B|-z)>m/2+vh$.
The preceding argument gives $L<q$ before $y$ is added. Orient
$y$ into a positive height at most $v$. The run and its translate
by this term overlap in at least $L-v$ consecutive cosets. Every
point in these cosets now has two representations, one using the
reserved term and one avoiding it.

Apply Han, Liu and Zhong \cite[Lemma~3.2(2a)]{HLZ} with their
$A=S$, their $B$ the original terms underlying $B\cup\{y\}$,
and $R$ the terms whose signs we reversed. Take as starting
index a positive representative of the first coset of the overlap.
Here $\langle H,g\rangle=G$, and $h(L-v)>m/2\ge|\revision{\Sigma^{*}}(S)|/2$.
The lemma supplies signs for the remaining terms, preserving the
chosen signs, such that the sum $W$ of the remaining heights satisfies
\[
                             L-v+W<q .
\]
For completeness, the relevant case of their argument is short.
Keep the signs already chosen and orient each new term to have
height $j\le q/2$. The current run of doubly represented cosets
has length greater than $q/2$. Its union with the translate by the
new term is a run longer by $j$, or is the entire quotient.
Representations in the translate use the new term and those
in the old run avoid it. A full run would give two representations
of every point of $G$, contradicting the uniquely represented
sum retained under any signing. Iteration gives the strict
inequality above.

At least $k-1-z-a$ distinct nonunits of positive height are counted
by $B_0$ and the remaining terms together. Consequently
\[
 m+vh\le P(k-1-z-a)\le h(L+W)<m+vh ,
\]
a contradiction.
\end{proof}

\begin{updated}
\edit{It remains to treat $2\le m<M_0$. In the following proposition
and its proof, put $k=k(m)$.} Denote by
$\omega(m)$ and $\Omega(m)$ the numbers of prime factors of $m$
without and with multiplicity, respectively. Write $dC_m$ for the
subgroup of multiples of $d$. When $m=dn$ and $A\subseteq C_n$, put
$d\cdot A=\{da:a\in A\}\subseteq C_m$.
\edit{For each exceptional order, Table~\ref{tab:witness} gives
a set of nonunits and a set containing $1$. The following proposition
shows that both sets have maximum size.}
\end{updated}

\begin{table}[!htb]
\centering
\ifdefined\ShowEarlierChanges\color{blue}\fi
\caption{Maximum zero-sum free sets at the four exceptional orders.}\label{tab:witness}
\begin{tabular}{rrll}
\toprule
$m$&$a(m)$&A set of nonunits&A set containing $1$\\
\midrule
12&4&$\{2,3,6,8\}$&$\{1,3,4,10\}$\\
18&5&$\{2,3,6,8,14\}$&$\{1,3,4,5,16\}$\\
24&6&$\{2,6,8,9,20,21\}$&$\{1,3,4,5,6,22\}$\\
30&7&$\{2,5,12,15,20,22,27\}$&$\{1,3,4,5,6,7,28\}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:finite}
For each $2\le m<101\,476$ there is a zero-sum free set of size
$k(m)$ containing $1$. At $12,18,24,30$ there is also a zero-sum free set
of nonunits of size $k(m)$, and no unrestricted zero-sum free set
of size $k(m)+1$. At every other order in this range every
$k(m)$-element subset of nonunits has a nonempty zero sum.
\end{proposition}
\begin{updated}
\begin{proof}
\edit{The construction at the start of this section gives the lower
bound.} We describe the exclusions below. Supplement~II proves the bounds used in the
finite calculation, including a direct proof of the four maxima.
Supplement~III gives the data, verification procedure and independent
checks. Each order is assigned to a single test in \file{ledger.csv}.
\begin{center}
\begin{tabular}{lr}
\toprule
Argument & Number of orders\\
\midrule
Orders through $200$, outside the exceptions & 195\\
The four maxima & 4\\
Prime powers above $200$ & 9\,765\\
Sum of subgroup capacities & 47\,200\\
Two subgroups and their intersection & 14\,785\\
Field estimates for $\Omega(m)\le3$ & 2\,813\\
Split searches above $200$ & 74\\
Remaining orders with $\omega(m)=2$ & 185\\
Remaining odd orders with $\omega(m)\ge3$ & 3\,657\\
Remaining even orders with $\omega(m)\ge3$ & 22\,796\\
\midrule
Total &101\,474\\
\bottomrule
\end{tabular}
\end{center}

For $201\le m<M_0$ we have $18\le k\le450$. Lemma~1 of Supplement~II
gives lower bounds $F_t$ for $|\Sigma^{*}(A)|$ when $|A|=t$ and
$A$ is zero-sum free. We may take $F_t$ nondecreasing by restricting
to subsets. In particular $F_k>(k+1)^2/4$. A proper
subgroup has order at most $m/2\le(k+1)^2/4$ for even $m$ and
at most $m/3<(k+1)(k+2)/6$ for odd $m$. Thus every such $k$-set
generates $C_m$, excluding prime powers. For other orders, assign
each nonunit to a prime divisor $p$ of $m$ dividing it. At most
$c_p=\max\{t\le k:F_t\le m/p\}$ terms can be assigned to $p$.
This excludes the order if $\sum_{p\mid m}c_p<k$.

If $x$ and $y$ terms are assigned to distinct primes $p$ and $q$,
respectively, then
\[
 \left\lceil\frac{F_{(x-q+1)_+}}{q}\right\rceil+
 \left\lceil\frac{F_{(y-p+1)_+}}{p}\right\rceil
 \le \frac{m}{pq}+1 .
\]
\checked{Write $A_p,A_q$ for the two parts, $K=pqC_m$ and
$R_s=\Sigma^{*}(A_s)\cap K$ for $s=p,q$.
If possible, reserve $q-1$ terms of $A_p$ outside $K$.
Their subset sums cover $pC_m/K$ by Cauchy--Davenport.
Thus a sum of reserved terms translates a largest fibre of the
remaining sums into $K$, giving $|R_p|\ge\lceil F_{x-q+1}/q\rceil$.
Otherwise at least $(x-q+1)_+$ terms already lie in $K$.
Interchange $p,q$ for $R_q$. By \eqref{eq:basic} in $C_m$,
$R_p\cap(-R_q)=\{0\}$, whence $|R_p|+|R_q|\le |K|+1$.}

\edit{We obtain further restrictions by projecting $C_m$ onto a
quotient with kernel of odd prime order $P$. Orient opposite cosets
alike.}
The original empty sum becomes a uniquely represented target.
In a coset containing $d$ terms, choosing $r$ gives at least
$\min(P,1+r(d-r))$ lifts by Dias da Silva and Hamidoune \cite{DH}.
Combining cosets by Cauchy--Davenport and treating the zero and
involution cosets separately gives necessary inequalities on
the numbers of terms in the cosets. Section~2 of Supplement~II
gives these inequalities, including the interpolation argument
for the original target. For even $m=2n$ write $S=(2\cdot A)\cup B$ with
$B$ odd. Then
\[
             |\Sigma^{*}(A)|+|\Sigma^{*}(B)\cap 2C_m|\le n+1 .
\]
We combine this inequality with projections modulo the odd prime
divisors of $m$ to bound $|B|$. Every odd nonunit is divisible by at
least one of these primes.

\edit{For the exact searches, write $m=dn$ and split the set into
$d\cdot A$ and the terms $B$ outside $dC_m$.}
If both parts are zero-sum free then their union is zero-sum free
precisely when
\[
 \Sigma^{*}(A)\cap\bigl(-\{j\in C_n:dj\in\Sigma^{*}(B)\}\bigr)=\{0\}.
\]
Represent residues by bits. \checked{Represent each direction up to sign by
$1\le x\le\lfloor m/2\rfloor$, including the involution only once
when $m$ is even. For a list $R$ of distinct directions let
$D=\Sigma^{*}(R)$} be its support and $E$ the sums having a unique representation.
Starting with $D=E=\{0\}$, adjoining $x$ gives
\[
 D'=D\cup(D+x),\qquad
 E'=(E\setminus(D+x))\cup((E+x)\setminus D).
\]
If $E'$ is empty no extension can work. Otherwise the possible
supports of zero-sum free signings are $D'-v$ for $v\in E'$,
\edit{by the identity for sign changes above.} Multiplication by units allows one
representative per orbit. When the two parts are normalized
separately, the intersection test uses every relative unit
multiplier modulo $n$. Each such multiplier lifts to a unit
modulo $m$ by the Chinese remainder theorem.

\edit{For each numerical exclusion, the program checks that the
assigned order occurs in the input of the test and is absent from
its list of survivors.} At $12,18,24,30$ it checks
Table~\ref{tab:witness} and excludes unrestricted sets of size
$k+1$. A separate enumeration tests whether
\checked{$\prod_{x\in R}(1+X^x)$} modulo $X^m-1$ has a coefficient equal
to one for any list \checked{$R$} of $k+1$ distinct unsigned directions.
None does. The command \file{python check\_all.py --jobs 2} in
the verification directory repeats all $67$ calculations and
checks the coverage of the $101\,474$ orders.
\end{proof}

\begin{proof}[\edit{Completion of the proof of Theorem~\ref{thm:classification}}]
For $m\ge M_0$, Theorem~\ref{thm:effective} gives
$b(m)<k(m)\le a(m)$. For $2\le m<M_0$,
Proposition~\ref{prop:finite} gives the same comparison except
at $12,18,24,30$, where $b(m)=a(m)=k(m)$.
\end{proof}
\end{updated}

\clearpage
\begin{updated}
\section[Two further questions of Devitt and Lam]{\edit{Two further questions of Devitt and Lam}}\label{sec:frequencies}
\currentedit{Devitt and Lam \cite[p.~95]{EG} also asked whether $a(m)$ is
almost always nondecreasing and whether $a(m)=j(m)$ infinitely often.
Since $a(m)=\Ol(C_m)-1$, where $\Ol(C_m)$ is the Olson constant,
the formula of Han, Liu and Zhong \cite[Theorem~1.2(1)]{HLZ} gives
the following answers. We count integers $m\ge2$.}

\begin{corollary}\label{cor:descents}
As $X\to\infty$,
\[
 \#\{m\le X:a(m)>a(m+1)\}=\frac X4+O(\sqrt X).
\]
\end{corollary}
\begin{corollary}\label{cor:equal}
As $X\to\infty$,
\[
 \#\left\{m\le X:a(m)=
 \left\lfloor\frac{\sqrt{8m+9}-1}{2}\right\rfloor\right\}
 =\frac{3X}{4}+O(\sqrt X).
\]
\end{corollary}
\begin{proof}[Proof of Corollaries~\ref{cor:descents} and~\ref{cor:equal}]
Put $r=\lceil\sqrt{2m}\rceil-1$ and
$\mathcal E=\{25T_s:s\ge1,\ s\equiv1,2\pmod4\}$.
For all sufficiently large $m$, the cited theorem gives
\[
 a(m)=
 \begin{cases}
 r-1 &\text{if $m$ is odd, $m\notin\mathcal E$ and $m<T_r-1$,}\\
 r &\text{otherwise.}
 \end{cases}
\]
Fix a sufficiently large $r$. Its block of indices and the initial
part of that block are
\[
 I_r=\{m:r^2/2<m\le(r+1)^2/2\},\qquad
 J_r=\{m\in I_r:m\le T_r-2\}.
\]
Since $j(m)=\max\{t:T_t\le m+1\}$, it equals $r-1$ on $J_r$
and $r$ on $I_r\setminus J_r$. The first element of $I_r$ is
odd, and
\[
 |I_r|=r+O(1),\qquad L_r:=|J_r|=\lceil r/2\rceil-2 .
\]
Every member of $\mathcal E$ is odd, since $T_s$ is odd for
$s\equiv1,2\pmod4$. Moreover,
\[
 25T_s=T_{5s+2}-3\in I_{5s+2}.
\]
Thus $I_r$ contains at most one such member. If present, it is the
penultimate element of $J_r$ and hence is not its first element.
Write $e_r=|\mathcal E\cap I_r|$.

Every descent within $I_r$ ends at an odd member of $J_r$
outside $\mathcal E$, other than the first element, and conversely.
No descent crosses a block boundary. On $J_r$ the equality
$a(m)=j(m)$ fails exactly at the even indices and the members of
$\mathcal E$. It holds everywhere else in $I_r$. Thus the numbers
of descents and failures of equality in a complete block are,
respectively,
\[
          \lceil L_r/2\rceil-1-e_r,\qquad
          \lfloor L_r/2\rfloor+e_r .
\]
Both are $|I_r|/4+O(1)$. There are $O(\sqrt X)$ complete blocks
up to $X$, and the last incomplete block has length $O(\sqrt X)$.
Summation proves both formulas.
\end{proof}

\edit{The two corollaries also determine the largest possible upper
density of a set on which $a(m)$ is nondecreasing.}
All sufficiently large descent pairs are disjoint, since they
start at even indices. Any set on which $a(m)$ is nondecreasing
must omit at least one index from each such pair. Its upper
density is therefore at most $3/4$. This is attained by the set
$\{m:a(m)=j(m)\}$, since $j(m)$ is nondecreasing.

The error terms in both corollaries are optimal in order.
Indeed, on $I_r\setminus J_r$ there are no descents and equality
holds throughout. Taking differences at the endpoints of this
interval of length $r/2+O(1)$ rules out an error $o(\sqrt X)$.
\end{updated}

\section*{Acknowledgement}
{\raggedright\noindent
This work is supported by the National Natural Science Foundation of China,
grant no. 12371335.}

\section*{Declaration of generative AI and AI-assisted technologies}
\noindent
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\begin{updated}
\medskip
{\small
\noindent\textsc{Guoqing Wang}\\
School of Mathematical Sciences, Tiangong University,
Tianjin 300387, P.R. China\\
\emph{E-mail address}\quad
\href{mailto:gqwang1979@aliyun.com}{\texttt{gqwang1979@aliyun.com}}

\medskip
\noindent\textsc{Xiangneng Zeng}\\
Sino-French Institute of Nuclear Engineering and Technology,
Sun Yat-Sen University, Guangzhou 510275, P.R. China\\
\emph{E-mail address}\quad
\href{mailto:zengxneng@mail.sysu.edu.cn}{\texttt{zengxneng@mail.sysu.edu.cn}}
\par}
\end{updated}
\end{document}